\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[letterpaper,textwidth=15.65cm,textheight=23.25cm,
            centering,headsep=17pt]{geometry}
\usepackage{microtype,xcolor,needspace}
\definecolor{ink}{HTML}{194B65}
\usepackage[unicode,colorlinks=true,allcolors=ink,bookmarksnumbered]{hyperref}
\ifdefined\pdfgentounicode\pdfgentounicode=1\fi
\ifdefined\pdfinterwordspaceon\pdfinterwordspaceon\fi
\allowdisplaybreaks[1]
\theoremstyle{remark}

\numberwithin{equation}{section}

\usepackage{esint,bm,mathrsfs}

\title[Sharp Exponential Concentration on the Boolean Cube]{Sharp Exponential Concentration on the Boolean Cube}
\author[Y. Peng]{Yibo Peng\textsuperscript{1}}
\author[H. Tang]{Haotian Tang\textsuperscript{1}}
\author[Z. Zheng]{Zhihao Zheng\textsuperscript{2}}
\makeatletter
\renewcommand{\@setauthors}{%
  \begingroup
    \centering\author@andify\authors
    \vskip 12pt
    {\normalsize\scshape\authors\par}
    \vskip 5pt
    {\footnotesize
      \textsuperscript{1}\,School of Mathematical Sciences, Beijing Normal University, Beijing, China\par
      \textsuperscript{2}\,School of Physics and Astronomy, Beijing Normal University, Beijing, China\par}
    \vskip 6pt
  \endgroup}
\makeatother
\date{}
\hypersetup{pdftitle={Sharp Exponential Concentration on the Boolean Cube},pdfauthor={Yibo Peng, Haotian Tang, Zhihao Zheng}}

\begin{document}
\begin{abstract}
We prove the signed $L^1$ uncertainty conjecture of Polyanskiy and Samorodnitsky. For complex polynomials of degree at most $d$ on the Boolean cube with uniform probability, the optimal $L^\infty/L^1$ ratio is $\exp(nH(d/(2n))+O(\log(n+2)))$ uniformly for $0\le d\le n$, where $H$ is binary entropy in natural units.
\end{abstract}
\maketitle

\section{Introduction}
Polyanskiy and Samorodnitsky \cite[Section 4.3, after (70)]{PS} asked whether their nonnegative estimate extends to signed polynomials. In terms of counting measure the desired inequality for degree at most $\delta n$ reads
\[
 \max_x |f(x)|\le
 \exp[-n(\log2-H(\delta/2))+o(n)]\sum_x |f(x)|,\tag{PS}
\]
where \(H(t)=-t\log t-(1-t)\log(1-t)\). The \(o(n)\) is understood uniformly among such polynomials at each fixed \(\delta\). 

Here is a finite-dimensional estimate proving (PS) for every \(0\le\delta\le1\), even for complex coefficients. Let
\[
 N_{n,d}=\sup_{0\ne f:\{0,1\}^n\to\mathbb C,\ \deg f\le d}
            \frac{\|f\|_\infty}{2^{-n}\sum_x|f(x)|}
 \quad(0\le d\le n),\qquad
 D_{n,j}=\sum_{i=0}^j\binom ni .
\]
Here degree is the multilinear/Walsh degree (equivalently functions restricted from polynomials of total degree at most $d$). Then
\[
 \boxed{D_{n,\lfloor d/2\rfloor}\le N_{n,d}
       \le(n+2)^{17} D_{n,\lceil d/2\rceil}.}\tag{1}
\]
In particular for every sequence \(d_n/n\to\delta\in[0,1]\), \(n^{-1}\log N_{n,d_n}\to H(\delta/2)\); (PS) follows by multiplying the normalized $L^1$ inequality by \(2^{-n}\). The lower bound follows by squaring a Walsh kernel. The key step is the uniform polynomial comparison between a signed univariate extremizer and an alternating-root square, including the rightmost root-block edge where nearest-neighbor transfer alone would fail.

The proof of (1) uses only finite inequalities. The extra binomial weight in Section 4 is chosen to preserve log convexity up to the last pair of roots.

\section{Symmetrization and integer roots}

Given $f$, choose a point attaining the maximum absolute value. Translate by coordinate bit-flips (which preserve degree and uniform weights) to make that point the all-zero vertex. Multiply by a unit complex scalar so its value there is positive, normalize this value to 1, and take the real part. The new function has degree $\le d$, value 1 at zero, and pointwise absolute value no larger than the original normalized absolute value. Average it under all coordinate permutations. This further preserves the value 1 and degree $\le d$, and decreases the normalized $L^1$ norm by the triangle inequality. The result is a univariate real polynomial $P(k)$ in the Hamming weight \(k\), degree $\le d$. Indeed averaging a monomial in $r$ distinct 0-1 coordinates gives \(\binom kr/\binom nr\), a polynomial of degree $r$; summing its coefficients proves the reduction.

Write \(w_k=\binom nk\), \(0\le k\le n\). We may minimize \(\sum_{k=0}^n w_k|P(k)|\) over polynomials $P$ of degree $\le d$ with $P(0)=1$. A minimizer exists: the objective sublevel is bounded in all evaluation coordinates (strict positive weights), and evaluation at $d+1$ distinct grid points identifies the coefficient vector by the invertible Vandermonde matrix, so it is compact in the finite coefficient space. We claim a minimizer may be chosen with \textbf{exactly $d$ distinct roots in \(\{1,\ldots,n\}\)}. Suppose a minimizer currently has only $m<d$ such roots. There exists a nonzero polynomial $Q$ of degree $\le d$ vanishing at 0 and these roots, since the space of $d+1$ coefficients has at most $m+1<d+1$ homogeneous constraints. Some remaining grid point has $Q(k)$ nonzero: otherwise $Q$ would vanish at all $n+1$ points despite degree $\le d\le n$. Since the $m$ roots exhaust the grid zeros of $P$, each $k$ with $Q(k)\ne0$ satisfies $P(k)\ne0$. Thus each candidate collision time $-P(k)/Q(k)$ is finite and nonzero. For sufficiently small $t$ of either sign, all nonzero values of \(P+tQ\) retain their signs and all old zeros persist. Therefore the objective is affine in $t$ near zero. Minimality forces its slope to vanish. Choose the direction of $t$ toward a zero at any remaining point with $Q$ nonzero, then move to the first such collision (the least positive crossing parameter among the finitely many points for that direction). Until that parameter all signs used in the affine formula remain fixed, hence the objective is constant, including the endpoint by continuity. The new polynomial is another minimizer with at least one additional grid root, and $P(0)=1$ unchanged. Repeating finitely many times proves the claim. Since a nonzero polynomial of degree $d$ has at most $d$ distinct roots and $P(0)=1$, the selected minimizer is
\[
 P(k)=\prod_{i=1}^{d}(1-k/r_i),\qquad 1\le r_1<r_2<\cdots<r_d\le n.\tag{2}
\]
This reduction concerns an extremizer of the signed $L^1$ problem; an arbitrary input polynomial need not have only real grid roots.

\section{Alternating split and an outside-root bound}

Let $R$ be the set of all roots in (2), and let
\[
 P_1(k)=\prod_{i\ \mathrm{odd}}(1-k/r_i),\qquad
 P_2(k)=\prod_{i\ \mathrm{even}}(1-k/r_i),\qquad P=P_1P_2.
\]
Then $P_1(0)=1$ and $\deg P_1=\lceil d/2\rceil$. Its own roots are at spacings at least 2, simply because consecutive ones are separated by another distinct integer root of $P$. If $d=0$ both polynomials are one.

For every grid $k$ outside $R$,
\[
 |P_1(k)/P_2(k)|\le n^4 \quad(n\ge1).\tag{3}
\]
To see this, pair roots \((r_1,r_2),(r_3,r_4),\ldots\). The normalization product \(\prod (r_{2i}/r_{2i-1})\le n\), since the increasing root intervals telescope by \(r_{2i}\le r_{2i+1}\); an extra unpaired odd normalization factor is at most one. For pairs strictly left of $k$, the product of \((k-r_{2i-1})/(k-r_{2i})\) is at most $n$ by reverse-distance telescoping (the first numerator $\le n$, last positive integer denominator $\ge 1$, intermediate numerator no larger than preceding denominator). Pairs strictly right have distance quotient $\le 1$. At most one pair straddles $k$ and its quotient is at most $n$, both distances positive integers at most $n$. There may be one final unpaired odd numerator of modulus at most $n$. Combining gives (3). Thus outside $R$, \(P_1(k)^2\le n^4|P(k)|\). At $P_1$'s roots both vanish. The difficulty is $P_2$'s roots, where $P$ vanishes but $P_1$ may not; those values are controlled by the following whole-block argument.

\section{Integer root-block transport by weighted log convexity}

Let \(W_k=\binom{n+1}{k}\) for \(0\le k\le n\); then
\[
 w_k\le W_k=\frac{n+1}{n+1-k}w_k\le(n+1)w_k.\tag{4}
\]
The one extra Bernoulli coordinate in $W$ is useful to obtain log-convexity on the alternating missing-root positions all the way to the right boundary. We prove on every maximal consecutive run \([a,b]\subset R\) that the values of \(W_kP_1(k)^2\) along $P_2$'s roots in this run form a log-convex sequence with step two. In particular their maximum occurs at either end of that alternating sequence.

If a run has fewer than three roots of $P_2$ there is no interior step and the conclusion already holds. Otherwise let $k$ be an interior $P_2$ root in the sequence; both $k- 2$ and $k+2$ are roots of $P_2$ in the same run. Hence $k\pm 1$ are roots of $P_1$, while none of $k- 2$,$k$,$k+2$ are roots of $P_1$. All three values of \(P_1\) at those grid positions are nonzero. For a $P_1$ root $r$,
\[
 \frac{|(k-2-r)(k+2-r)|}{|k-r|^2}
 =\left|1-\frac4{(k-r)^2}\right|.
\]
On each side of $k$ list the increasing distances to roots of $P_1$. The nearest distance is exactly 1, subsequent distances are at least 3,5,... because roots of $P_1$ are separated by at least 2. There is no distance 2. For distance $\ge 3$ the factor \(1-4/d^2\) is positive, less than one and increasing with $d$. Therefore the product on that side is bounded below by the product obtained from \textbf{all odd distances} up to the available side length (replacing existing ones by the smallest permissible and adding more factors $<1$ only lowers it). The largest possible odd distances $L_-$,$L_+$ are the largest odd integers $\le k- 1$,$n- k$, respectively. These limits are positive at an interior position. For $L=2m+1$,
\[
 \prod_{j=0}^{m}\left|1-\frac4{(2j+1)^2}\right|=\frac{2m+3}{2m+1}=\frac{L+2}{L}
\]
as can be seen by separating the factor at $j=0$. For $m\ge1$ the remaining product is
\[
 \prod_{j=1}^m\frac{2j-1}{2j+1}\prod_{j=1}^m\frac{2j+3}{2j+1}
 =\frac1{2m+1}\cdot\frac{2m+3}{3}.
\]
The omitted factor is $3$. When $m=0$ it is the entire product. Multiplying both sides gives
\[
 \frac{|P_1(k-2)P_1(k+2)|}{P_1(k)^2}
 \ge\frac{L_-+2}{L_-}\frac{L_++2}{L_+}
 \ge\frac{k+1}{k-1}\frac{h+1}{h-1},\quad h=n+1-k.
 \tag{5}
\]
The final step uses \(L_-\le k-1,L_+\le h-1\) and monotonicity of \((L+2)/L\). This is exactly where $n+1$ rather than $n$ in (4) handles the right endpoint's parity.

Using
\[
 \frac{W_{k-2}W_{k+2}}{W_k^2}
  =\frac{k(k-1)h(h-1)}{(k+1)(k+2)(h+1)(h+2)},
\]
multiply the square of (5) by this ratio. We get the strict estimate
\[
 \frac{[W_{k-2}P_1(k-2)^2][W_{k+2}P_1(k+2)^2]}
 {[W_k P_1(k)^2]^2}
 \ge\frac{k(k+1)}{(k-1)(k+2)}\frac{h(h+1)}{(h-1)(h+2)}>1.\tag{6}
\]
Each factor exceeds one since the difference between numerator and denominator is 2. All denominators are positive at interior positions. The logarithms hence have increasing successive differences along the finite step-two sequence; a convex finite sequence is bounded above by the maximum of its endpoints (each interior value is no greater than the chord interpolation of the endpoints). This proves the desired root-block transport.

\section{The final root block}

We now bound each of these two possible endpoints by a nonroot grid value of the same $P_1$ with only a polynomial cost. The leftmost $P_2$ root in any run lies within one of its left endpoint $a$, hence within 2 of the nonroot $a-1$. The left nonroot exists even if $a=1$, since 0 is never a root. If the run has $b<n$, its rightmost $P_2$ root is within 2 of the nonroot $b+1$. Let $R_i$ denote the root set of $P_i$ for $i=1,2$. For any such $k$ and chosen nonroot $q$, \(|k-q|\le2\),
\[
 \frac{|P_1(k)|}{|P_1(q)|}\le\prod_{r\in R_1}(1+2/|q-r|)
 \le\prod_{j=1}^n (1+2/j)^2\le(n+2)^4 .
\]
For the second inequality there are at most two distinct roots at each positive integer distance from $q$; every other factor is bounded by this full product. The product identity uses \(\prod_{j=1}^n(1+2/j)=(n+1)(n+2)/2\). Also by adjacent binomial ratios \(W_k/W_q\le(n+1)^2\). Hence
\[
 W_kP_1(k)^2\le(n+2)^{10}W_qP_1(q)^2.\tag{7}
\]

The remaining case is the rightmost $P_2$ root $k$ in a run \([a,n]\) ending at $n$; then $k$ is either $n$ or $n-1$, and no right nonroot exists. Take instead \(q=a-1\), \(L=n-q\). We must compare directly across the entire possibly long block; the comparison below uses the entire run in a single product. Split the roots of $P_1$ into those in the run and the external roots (all below $q$).

For the inside roots, the product of distance quotients \(|k-r|/|q-r|\) is \textbf{at most one}. Indeed inside roots of $P_1$ alternate at spacing two from $a$ (or $a+1$) through $n$ (or $n-1$). Their distances from $q$, in increasing order, are either \(1,3,5,\ldots\) or \(2,4,6,\ldots\). If $k=n$ is a $P_2$ root, their distances from $k$ in reverse order are \(1,3,5,\ldots\). If $k=n- 1$ is the last $P_2$ root, then $n$ is $P_1$, and their distances from $k$ in increasing order are \(1,1,3,5,\ldots\) (short cases truncate this list). Each entry in either sorted numerator list is no larger than the corresponding entry in the denominator list. This proves the product inequality, including empty root lists.

For external roots $r<q$ their distances \(q-r\) are distinct with separation at least two, and \(\le q-1\). Moreover
\[
 \frac{|k-r|}{|q-r|}\le1+\frac L{q-r}.
\]
After replacing sorted distances by the smallest odd distances and including all allowed ones, the squared product is at most
\[
 \prod_{1\le j\le q-1,\ j\ \mathrm{odd}}(1+L/j)^2
 \le (q+1)\prod_{j=1}^{q}(1+L/j)
 =(q+1)\binom nq.\tag{8}
\]
Indeed pair each odd $j$ with $j+1\le q$ and use
\((1+L/j)/(1+L/(j+1))\le(j+1)/j\). The product of those last ratios is bounded by $q+1$ by telescoping over all consecutive indices (extra factors $\ge 1$); if $q$ is odd the unused final factor of the full product is $\ge 1$. For $q=0$ the bound is also exact with empty products, because no external roots exist. $P_1$ normalization factors cancel in all the distance ratios. Finally \(W_k\le(n+1)^2\) for $k=n$,$n-1$, and \(\binom nq\le W_q\). Thus (8) proves
\[
 W_kP_1(k)^2\le(n+2)^3 W_qP_1(q)^2,
\]
in particular (7) with room to spare. The binomial weight of the terminal block is paid exactly by the matched distance-pair product.

Combining (6),(7) and the terminal-block bound, for \textbf{every} root of $P_2$ the weighted square at that grid point is bounded above by \((n+2)^{10}\) times the value at some nonroot. The chosen nonroot may be reused: there are at most $n$ roots, so this costs only another polynomial, which is harmless at the required exponential scale.

\section{Completion of the proof and sharpness}

Sum the weighted squares. At $P_1$'s roots the terms vanish, and all $P_2$-root contributions have just been paid:
\[
 \begin{aligned}
 \sum_{k=0}^n w_k P_1(k)^2
 &\le\sum_{k=0}^n W_k P_1(k)^2\\
 &\le[1+n(n+2)^{10}]\sum_{k\notin R} W_k P_1(k)^2\\
 &\le(n+2)^{12}(n+2)^5\sum_{k\notin R} w_k |P(k)|\\
 &=(n+2)^{17}\sum_{k=0}^n w_k|P(k)|.
 \end{aligned}\tag{9}
\]
The third line uses (3),(4) and \([1+n(n+2)^{10}]\le(n+2)^{12}\). This is the central uniform signed-to-square comparison.

Let \(m=\lceil d/2\rceil\). Lift \(P_1\) to the binary cube via Hamming weight $k$. This is a multilinear polynomial of degree at most $m$ on the cube (since each power of \(\sum_i x_i\) reduces using \(x_i^r=x_i\) for integers $r\ge 1$). Its Walsh Fourier expansion has at most \(D_{n,m}\) possibly nonzero coefficients. At zero each Walsh character equals 1, so Parseval and Cauchy--Schwarz give
\[
 1=P_1(0)^2\le D_{n,m}\,2^{-n}\sum_{k=0}^n w_k P_1(k)^2.
\]
Together with (9) this gives \(2^{-n}\sum w_k|P(k)|\ge 1/[(n+2)^{17}D_{n,m}]\) for the selected $L^1$ minimizer. The reduction above then gives the bound for every original $f$, including signed nonsymmetric and complex input.

For the lower bound take $m_0=\lfloor d/2\rfloor$,
$K(x)=\sum_{|S|\le m_0}\chi_S(x)$ and $f=K^2$. Then $\deg f\le2m_0\le d$. Parseval gives mean $D_{n,m_0}$, and $|K|\le D_{n,m_0}$ with equality at zero, proving the lower bound.

For $0\le j\le n/2$ set $x=j/n$ with $n\ge1$. The binomial probabilities $b_i=\binom ni x^i(1-x)^{n-i}$ attain their maximum at $i=j$, since $b_{i+1}/b_i=(n-i)x/((i+1)(1-x))$ crosses one there for $j>0$. At $j=0$ the law is concentrated at zero. In either case
\[
 \frac1{n+1}\le b_j=\binom nj e^{-nH(x)}\le1.
\]
The coefficients $\binom ni$ increase up to $j$. Thus
\[
 \frac{e^{nH(x)}}{n+1}\le D_{n,j}\le (j+1)e^{nH(x)}.
\]
For the possible index $j=\lceil n/2\rceil$ beyond the midpoint, symmetry gives $2^{n-1}\le D_{n,j}\le2^n$. To control rounding at the other endpoint, observe that $H'$ decreases on $(0,1/2]$. Its integral over an interval of length $h\le1/n$ there is at most
\[
 \int_0^h\log(1/v)\,dv=h(1+\log(1/h))\le(1+\log n)/n .
\]
This proves the uniform $O(\log(n+2))$ rounding error in $nH(d/(2n))$. The polynomial factor $(n+2)^{17}$ contributes only $O(\log(n+2))=o(n)$ to the exponent. This proves (PS).\qed

\Needspace{12\baselineskip}
\section*{Lean formalization}
Lean 4 source files associated with this paper are available in the
\href{https://github.com/alizeisnotalice/PTZ-Lean/tree/main/Papers/sharp-exponential-concentration-on-the-boolean-cube}{PTZ Lean repository}. The files include auxiliary results and results stated under explicit hypotheses. Their coverage of the theorems in this paper has not been independently verified, and a complete formal verification of the paper is not claimed.

\section*{Declaration of AI use}
The authors used OpenAI Codex for mathematical reasoning, proof development, literature searches, drafting, revision and \LaTeX{} typesetting. In particular, Codex assisted with the alternating-root products and the uniform entropy estimate. The authors take full responsibility for the content of this paper.

\end{document}